\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}

\newcommand{\R}{\mathbb R}

\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{16 December 2026}
\begin{document}
\emergencystretch=3em
\title[Reversible cuts in maximizing paths]{Reversing a subarc at an end of a spatial volume maximizing path}
\begin{abstract}
On a spatial path maximizing convex hull volume at fixed
length, the distance from either endpoint increases
strictly when leaving it. We characterize every interior
zero of the one-sided radial speeds by an exact reversal
of a terminal piece preserving maximality. Such a cut
requires a jump of the tangent, with a positive lower
bound depending on the path. Cuts allowing reversal of
the same end are separated by a positive parameter gap.
Off these finite sets the endpoint distances have locally
Lipschitz inverses.
\end{abstract}
\maketitle

\section{Reversals}
In the spatial path problem of \cite[II.4]{K}, let
$M$ be the maximum of six times convex hull volume
among paths of length one. Let $\gamma:[0,1]\to\R^3$
be any maximizing arclength parametrization, translated
so $\gamma(0)=0$. Put $D=\gamma(1)$. Use the height
theorem \cite{Height}. The tangent has bounded variation
and all one-sided unit tangents $u$ satisfy
\[
                         u\cdot D\ge c>0
\]
for a constant $c$ of this path. The theorem also gives
$1/3\le|D|\le1/\sqrt3$. At an interior cut $s$ write
\[
       p=\gamma(s),\quad q=D-p,\quad
       u_-=\tau(s-),\quad u_+=\tau(s+).
\]
Reversing the prefix means traversing the first piece
backwards from $p$ to zero and then the remaining piece
translated by $-p$. Reversing the suffix means traversing
the first piece as given and then the remaining piece
backwards translated by $-q$.
Call a reversal admissible here if the resulting path
still attains $M$.

\begin{theorem}\label{main}
The following assertions hold for every interior cut.
\begin{enumerate}
\item $u_-\cdot p>0$ and $u_+\cdot q>0$.
\item $u_+\cdot p=0$ exactly when the prefix reversal
is admissible. Similarly $u_-\cdot q=0$ exactly when
the suffix reversal is admissible.
\item Either admissible reversal forces
\[
                u_-\cdot p>c/2,\qquad u_+\cdot q>c/2 .
\]
The jump $|u_+-u_-|$ exceeds $c/2$. Two distinct
prefix cuts with admissible reversals are separated
by more than $c/2$ in arclength, and likewise for
two suffix cuts.
\end{enumerate}
\end{theorem}
These are necessary restrictions. In particular the result
does not assert that a maximizing path has a corner.

\section{Proof}
From \cite[Section 3]{Height}, the two scalar products
with $p,q$ of either one-sided tangent are nonnegative.
The volume after translating the second piece by $w$,
in the normalization used above, is at least
\[
                      M+3M u\cdot w
\]
for either tangent $u$. Both copies of the cut point
are kept in taking the hull. With $w=-p$, vanishing
of either product with $p$ suffices for the prefix
reversal to be admissible. Conversely if that reversal
is admissible, its initial displacement at the joint is
$-p$ and its outgoing tangent there is $u_+$. Applying
the same nonnegativity at this new cut gives
$u_+\cdot(-p)\ge0$, hence $u_+\cdot p=0$.
The suffix result follows by reversing the full path.

The new chord after prefix reversal is $q-p$. Its
strict height property gives, in the original order,
\[
          u\cdot(p-q)>0\quad\text{on the prefix},
   \qquad u\cdot(q-p)>0\quad\text{on the suffix}.
\]
Here at the cut itself one uses the incoming tangent
on the prefix and the outgoing one on the suffix.
The inequalities hold also after an admissible suffix
reversal, which gives chord $p-q$ and negates the
suffix tangents. Combining with the original height
lower bound yields
\begin{equation}\label{both}
           u\cdot p>c/2\ \text{on the prefix},\qquad
           u\cdot q>c/2\ \text{on the suffix}.
\end{equation}
In particular $u_-\cdot p$ could not have vanished:
it would imply prefix admissibility, contradicting
\eqref{both}. The same argument gives $u_+\cdot q>0$.

In the prefix case $(u_--u_+)\cdot p>c/2$ and $|p|\le1$.
In the suffix case use $(u_+-u_-)\cdot q>c/2$.
For two prefix cuts $s<t$ with admissible reversals,
the right tangent $u$ at $s$ satisfies
\[
           u\cdot\gamma(s)=0,\qquad
           u\cdot\gamma(t)>c/2
\]
by applying \eqref{both} at $t$. Since $\gamma$ is
one-Lipschitz, $t-s>c/2$. Reverse the traversal for
the suffix assertion. This proves Theorem~\ref{main}.

\section{Consequences}
The initial distance $r(s)=|\gamma(s)|$ has positive
left derivative at every interior point. Its right
derivative is nonnegative and vanishes precisely on
the finite set of admissible prefix cuts. It is strictly
increasing, since it is nondecreasing and no interval
can be constant. On any compact interval avoiding these
cuts the one-sided derivatives are bounded below by a
positive constant. Indeed the tangent has one-sided
limits, the radial unit vector is continuous away from
zero, and near zero it tends to $\tau(0+)$, giving
limiting derivative one. At the other end use the
strict chord height. A sequence contradicting a positive
bound would converge along a subsequence from one side
to a point with zero derivative on that side. Integrating
gives a Lipschitz inverse there. All conclusions apply
from the other endpoint as well. In particular for a
continuously differentiable unit-speed maximizer both
radial coordinates give bi-Lipschitz parametrizations.

If $V$ is total variation of the unit tangent, the
union of the two exceptional sets has cardinality
at most $2V/c$ by the jump estimate. At each such cut
the two chord bounds from \cite{Height}, applied to
$p+q$ and either sign of $p-q$, yield
\[
     \frac19+2|p\cdot q|\le |p|^2+|q|^2
                                 \le\frac13-2|p\cdot q|.
\]
The signs also localize both pieces. On the prefix
$u\cdot p>|u\cdot q|$ and on the suffix
$u\cdot q>|u\cdot p|$. Thus both pieces are themselves
Lipschitz graphs over their own chords, by \eqref{both}.

The supporting file \texttt{Item20Radial.lean} verifies
the scalar reversal, jump, count, cone and chord
inequalities. The geometric characterization and the
one-sided limit arguments are written proofs.

\end{document}